\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\numberwithin{equation}{section}
\newcommand{\one}{\mathbf{1}}
\newcommand{\Path}{\mathcal{P}}
\newcommand{\Ext}{\mathcal{E}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\dd}{\,\mathrm{d}}

\title{Semi-inducibility of the symmetric six-edge path\\
at fixed edge density}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We determine the maximum density of a path with three consecutive red
edges followed by three blue edges in a red--blue complete graph of
prescribed red density. For red density $\beta\le 1/2$, the maximum
limiting labeled density is $\beta^2(1-\beta)^2/(1+\sqrt{\beta})$.
It is attained by making precisely the pairs inside a set of relative
size $\sqrt{\beta}$ red. We prove that this is the unique extremal
graphon up to the choice of the set, with the additional possibility
of reversing the colors at $\beta=1/2$. Reversal gives the answer for
all other densities. This proves the case $\ell=3$ of a conjecture of
Balogh, Lidick\'y, Mubayi, Pfender and Volec. At each fixed density we
bound the $L^1$ distance to the extremal family linearly in the deficit.
The best constant has order $(1-2\beta)^{-1}$ as $\beta$ approaches
$1/2$ from below.
\end{abstract}

\section{Introduction}

How many ordered six-edge paths in a red--blue complete graph begin
with three red edges and end with three blue edges? Write $\Path=P_{E^3N^3}$
for this pattern, where $E$ denotes a red pair and $N$ a blue pair.
A copy is an injection of the seven vertices of $\Path$ that respects
the six colors. The other fifteen pairs are unrestricted. If the
proportion of red pairs is prescribed and at most one half, we show
that concentrating all the red pairs in a single clique is
asymptotically optimal.

Allowing unrestricted pairs in the inducibility problem of Pippenger
and Golumbic~\cite{PG} gives the semi-inducibility problem introduced
by Basit, Granet, Horsley, K\"undgen and Staden~\cite{BGHKS}.
For paths, much of the early work concerned alternating colors
\cite{BGHKS,CCN}. Balogh, Lidick\'y, Mubayi, Pfender and
Volec~\cite{BLMPV} studied semi-inducibility at fixed red density.
For the path $P_{E^2N^2}$ they determined the full density function
and proved a stability theorem \cite[Theorem~1.4]{BLMPV}.
They conjectured that for every $\ell\ge 2$ a clique with isolated
vertices or its complement is asymptotically extremal for
$P_{E^\ell N^\ell}$, and reported evidence from flag algebra
computations for $\ell=3$ \cite[Conjecture~1 and the preceding
paragraph]{BLMPV}.

For an $n$-vertex red--blue complete graph $G$, let $N_{\Path}(G)$
be the number of copies just defined and $\rho(G)$ the fraction of
its $\binom n2$ pairs that are red. Following
\cite[Definitions~1 and~2]{BLMPV}, let $I(\Path,\beta)$ be the
supremum of the limits of $N_{\Path}(G_n)/n^7$ over sequences with
$|V(G_n)|=n$ and $\rho(G_n)\to\beta$ for which the limit exists.

Our first theorem settles the case $\ell=3$ of
\cite[Conjecture~1]{BLMPV}.

\begin{theorem}\label{thm:finite}
For every $\beta\in[0,1]$,
\[
 I(\Path,\beta)=
 \frac{\beta^2(1-\beta)^2}{1+\sqrt{\min\{\beta,1-\beta\}}}.
\]
For $\beta\le 1/2$, color all pairs inside a set of
$\lfloor n\sqrt{\beta}\rfloor$ vertices red and all remaining pairs
blue. This sequence attains the limit. For $\beta\ge 1/2$, the same
holds with the colors exchanged and $\beta$ replaced by $1-\beta$.
\end{theorem}

We prove a graphon version that also characterizes equality. A graphon
is a symmetric measurable function $W\colon[0,1]^2\to[0,1]$. We use
Lebesgue measure throughout and identify functions that agree almost
everywhere. Write
\[
 b=\int_{[0,1]^2} W,\qquad c=1-b,\qquad p=\sqrt b,
\]
and define
\[
 F(W)=\int_{[0,1]^7}
 \prod_{i=1}^{3} W(x_i,x_{i+1})
 \prod_{i=4}^{6} \bigl(1-W(x_i,x_{i+1})\bigr)
 \dd x_1\cdots\dd x_7 .
\]
Reversing the path shows that $F(1-W)=F(W)$. For a measurable
$C\subseteq[0,1]$, put $W_C=\one_{C\times C}$. When $b\le 1/2$, let
$\Ext_b$ consist of the graphons $W_C$ with $|C|=p$, together with
their complements if $b=1/2$.

\begin{theorem}\label{thm:graphon}
For a graphon $W$ of density $0\le b\le 1/2$,
\begin{equation}\label{eq:bound}
 F(W)\le \frac{b^2c^2}{1+p}=b^2c(1-p),
\end{equation}
with equality precisely when $W\in\Ext_b$. If $b>0$, set
$\Delta=b^2c(1-p)-F(W)$. There is a $W_*\in\Ext_b$ such that
\begin{equation}\label{eq:stability}
 \norm{W-W_*}_1\le \frac{8(b^{-1}+b^{-2})}{\eta_b}\,\Delta,
 \qquad
 \eta_b=
 \begin{cases}
  1/162 & 0<b\le 4/9,\\
  3(1-2b)/20 & 4/9<b<1/2,\\
  (p-b)^2/400 & b=1/2.
 \end{cases}
\end{equation}
For $b>1/2$ the conclusions apply to $1-W$ at density $1-b$.
\end{theorem}

The right side of \eqref{eq:bound} has a direct interpretation. For
$W_C$ the first four points of the path must lie in $C$, and the fifth
must lie outside $C$. The next edge is then automatically blue and the
last edge is blue with probability $c$. This gives $p^4(1-p)c$.
The case $b=0$ is immediate since $W=0$ almost everywhere. In the proof
we therefore assume $0<b\le 1/2$.

\subsection*{Proof strategy}

Let $d$ be the red degree function. We measure the failure of the red
graphon to be a clique by the mass of blue pairs weighted at each end
by the red degree,
\[
 D=\iint d(x)\bigl(1-W(x,y)\bigr)d(y)\dd x\dd y.
\]
Let $E$ be the analogous quantity with the colors exchanged. A degree
threshold converts a bound on $D$ into an $L^1$ estimate. The main
task is thus to bound the deficit below by a positive multiple of
$D$, or of $\min\{D,E\}$ when the colors play symmetric roles.

For $b\le 1/3$ we obtain the bound in Section~\ref{sec:small} by
expanding the two monochromatic arms of the path. A coefficient in this
expansion changes sign at $1/3$. For larger densities we separate
the constant functions
from their orthogonal complement. On this complement the two compressed
operators are negatives of each other. This gives a common set of
moments for the two arms. In Section~\ref{sec:center} we extract a
squared norm and a Gram determinant that both vanish at a clique. We
choose the coefficient of the determinant to cancel the term linear in the deviation of
$D+E$ from its clique value. A two-color inequality controls the
remaining product $DE$, leading to the scalar estimates of
Section~\ref{sec:scalar}. In Section~\ref{sec:finite} we transfer
the bound to finite graphs and deduce an edit distance estimate
for near-extremal colorings (Corollary~\ref{cor:finite}).

\section{Degree weights and the two colors}\label{sec:weights}

On real $L^2[0,1]$ let $A$ and $B$ be the integral operators with
kernels $W$ and $1-W$, respectively. Both are self-adjoint and
$A+B$ is the orthogonal projection onto the constants. We write
$\one$ for the constant function of value one and identify scalars
with constant functions in function expressions. Integrating from the
ends of the path towards the middle vertex gives
\begin{equation}\label{eq:arms}
 F(W)=\ip{A^3\one}{B^3\one}.
\end{equation}
Define
\begin{align*}
 d&=A\one, & u&=Ad, & U&=Bd=b-u, & V&=A(1-d)=d-u,\\
 D&=\ip{d}{U}, & E&=\ip{1-d}{V}, & H&=\ip{U}{V}.
\end{align*}
All these functions and numbers are nonnegative. Exchanging colors
interchanges $U$ and $V$, and also $D$ and $E$. In particular,
\begin{align*}
 D&=\iint d(x)(1-W(x,y))d(y)\dd x\dd y,\\
 E&=\iint (1-d(x))W(x,y)(1-d(y))\dd x\dd y.
\end{align*}

\begin{lemma}\label{lem:mixed}
For $b\le 1/2$ we have $DE\le cH$.
\end{lemma}

\begin{proof}
In the double integral for $DE$ insert $1=W(x,y)+(1-W(x,y))$.
In the first term bound $V(y)$ by $\int(1-d)=c$, and in the second
bound $U(x)$ by $\int d=b$. By symmetry of the kernel,
\begin{align*}
 DE
 &=\iint d(x)U(x)(1-d(y))V(y)\dd x\dd y\\
 &\le c\int d\,U\,A(1-d)+b\int (1-d)V\,Bd\\
 &=\int \bigl(cd+b(1-d)\bigr)UV\le cH,
\end{align*}
where the last step uses $b\le c$.
\end{proof}

We record the geometric consequence of a small value of $D$ before
turning to the path estimate.

\begin{lemma}\label{lem:clique}
If $b>0$, there is a measurable $C$ of measure $p$ such that
\[
 \norm{W-W_C}_1\le 8(b^{-1}+b^{-2})D .
\]
\end{lemma}

\begin{proof}
Take $C_0=\{x:d(x)\ge b/2\}$. Restricting the integral for $D$ to
$C_0^2$ gives $\int_{C_0^2}(1-W)\le 4D/b^2$. On $C_0^c$ we have
$u=Ad\le d<b/2$, so $U=b-u\ge b/2$. Consequently
$\int_{C_0^c}d\le 2D/b$. Counting pairs with either end outside
$C_0$ gives
\begin{equation}\label{eq:threshold}
 \norm{W-W_{C_0}}_1
 \le \int_{C_0^2}(1-W)+2\int_{C_0^c}d
 \le 4D/b^2+4D/b .
\end{equation}
Enlarge or shrink $C_0$ to a set $C$ of measure $p$. This is possible
since $t\mapsto |S\cap[0,t]|$ is continuous for every measurable $S$.
By nesting and the density constraint,
\[
 \norm{W_{C_0}-W_C}_1
 =\bigl\lvert |C_0|^2-b\bigr\rvert
 =\left|\int(W_{C_0}-W)\right|\le \norm{W-W_{C_0}}_1 .
\]
The triangle inequality now proves the claim.
\end{proof}

By Lemma~\ref{lem:clique}, the following estimate suffices to complete
the proof of Theorem~\ref{thm:graphon}.

\begin{proposition}\label{prop:target}
With $\eta_b$ as in \eqref{eq:stability},
\[
 \Delta\ge
 \begin{cases}
  \eta_b D & 0<b<1/2,\\
  \eta_b\min\{D,E\} & b=1/2 .
 \end{cases}
\]
\end{proposition}

\section{A direct expansion at small densities}\label{sec:small}

Write $m_i=\ip{\one}{A^i\one}$ and $v=m_2-b^2=\norm{d-b}_2^2$.
The bound $\norm{A}_{\mathrm{op}}\le p$ follows from
Cauchy--Schwarz, since
\[
 \norm{Af}_2^2\le \left(\int W^2\right)\norm{f}_2^2\le b\norm{f}_2^2 .
\]
This suggests measuring how far $u$ is from satisfying $Au=pu$,
an identity that holds for $W_C$ with $|C|=p$.

\begin{lemma}\label{lem:small}
If $0<b\le 1/3$, then $\Delta\ge D/162$.
\end{lemma}

\begin{proof}
Put
\[
 T=p\norm{u}_2^2-\ip{u}{Au},\qquad R=\ip{U}{AU},\qquad
 S=\norm{Au-pu}_2^2 .
\]
We claim the identity
\begin{equation}\label{eq:direct}
 \begin{aligned}
 \Delta={}&\bigl((1-b-p)^2+v\bigr)D+bH\\
 &+\frac{1-3b}{p}\,T+\left(\frac1p-p-1\right)R+S .
 \end{aligned}
\end{equation}
Indeed, $B^2\one=c-d+u$ and
$B^3\one=1-2b+m_2-cd+u-Au$, so \eqref{eq:arms} gives
\[
 F(W)=(1-2b+m_2)m_3-cm_4+m_5-m_6 .
\]
Self-adjointness yields
\begin{align*}
 D&=b^2-m_3, & H&=D-bm_2+m_4,\\
 T&=pm_4-m_5, & R&=b^3-2bm_3+m_5,\\
 S&=m_6-2pm_5+bm_4 .
\end{align*}
Substitution in \eqref{eq:direct} gives the coefficients
$-(1-2b+m_2),c,-1,1$ of $m_3,m_4,m_5,m_6$, respectively.
The remaining terms sum to $b^2c(1-p)$ using $p^2=b$.

The operator norm bound gives $T\ge0$, and $R\ge0$ since both $U$
and the kernel of $A$ are pointwise nonnegative. For $b\le 1/3$,
\[
 1-b-p\ge \frac23-\frac1{\sqrt3}>\frac1{12}.
\]
In particular $(1/p)-p-1=(1-b-p)/p>0$. Thus every term in
\eqref{eq:direct} is nonnegative, and
$\Delta\ge (1-b-p)^2D\ge D/162$.
\end{proof}

\section{Centering the two path operators}\label{sec:center}

For the rest of the proof of Proposition~\ref{prop:target} assume
$1/3\le b\le 1/2$. Set
\[
 a=c-b,\qquad e=bc,\qquad q=p-b,\qquad g=d-b .
\]
Let $\Pi f=f-\int f$ and let $L=\Pi A\Pi$. With respect to the
orthogonal decomposition into constants and mean-zero functions we have
\[
 A=\begin{pmatrix}b&g^*\\g&L\end{pmatrix},
 \qquad
 B=\begin{pmatrix}c&-g^*\\-g&-L\end{pmatrix},
 \qquad g^*f=\ip{g}{f}.
\]
Here the lower left entries act by scalar multiplication of the
indicated functions. Put $j=Lg$ and $k=Lj$, and use the moments
\[
 v=\norm{g}_2^2,\quad w=\ip{g}{j},\quad
 z=\norm{j}_2^2=\ip{g}{k},\quad y=\ip{j}{k},\quad t=\norm{k}_2^2 .
\]
The two expressions for $z$ agree by self-adjointness of $L$.

\subsection{The moments of the two arms}

Applying the block matrices twice gives
\[
 u=b^2+v+bg+j,\qquad B^2\one=c^2+v-cg+j .
\]
In particular $U=e-v-bg-j$ and $V=e-v+cg-j$. Taking the inner
products from Section~\ref{sec:weights} gives
\begin{equation}\label{eq:mixedmom}
 \begin{aligned}
 D&=b(e-2v)-w,\qquad E=c(e-2v)+w,\\
 H&=e^2-3ev+v^2-aw+z .
 \end{aligned}
\end{equation}
Thus the sum of the two degree weights depends only on the variance
of the red degree. Write
\begin{equation}\label{eq:h}
 r=D+E=e-2v,\qquad h=r-q^2=2(bq-v),
\end{equation}
where $e=q^2+2bq$. Since $r,v\ge0$, we have $-q^2\le h\le 2bq$.

One more application of the matrices gives
\begin{align*}
 A^3\one&=b^3+2bv+w+(b^2+v)g+bj+k,\\
 B^3\one&=c^3+2cv-w-(c^2+v)g+cj-k .
\end{align*}
The inner product of the mean-zero parts is
\[
 -(b^2+v)(c^2+v)v+a(v-e)w-(1-3e+2v)z+ay-t .
\]
Adding the product of the constant parts yields
\begin{equation}\label{eq:momentF}
 \begin{aligned}
 F(W)&=f(v)+a(1-2e+3v)w-w^2-(1-3e+2v)z+ay-t,\\
 f(v)&=e^3+e(2-5e)v+(6e-1)v^2-v^3 .
 \end{aligned}
\end{equation}

\subsection{Two terms that vanish at a clique}

For $W=W_C$ with $|C|=p$, the relation
$Af=\one_C\int_C f$ gives
\[
 g=p(\one_C-p),\qquad v=bq,\qquad j=qg,\qquad k=q^2g .
\]
In particular $h=0$. To complete the square in $t-ay$, start with
$k-(a/2)j$. At the clique this vector equals $\lambda g$, where
$\lambda=q^2-aq/2=q(p-1/2)$. This leads to the two nonnegative
quantities
\[
 X=\norm{k-\tfrac a2j-\lambda g}_2^2,\qquad
 P=vz-w^2 .
\]
The second is the Gram determinant of $g,j$, which is nonnegative by
Cauchy--Schwarz. Both vanish at the clique.

\begin{lemma}\label{lem:decomp}
Define
\begin{align*}
 m&=\frac{a}{4bq},&
 J&=\frac{4p^4-4p^3+4p^2+4p+1}{16},\\
 K&=\frac34-q-h-mv,&
 Z&=J+\frac{mb(3p-1)}4+\frac{(1-m)h}{8},\\
 Q_0&=a\left(\frac{1+2q}4+mb(1-p)\right),&
 \theta&=\frac{a(1+m)}2 .
\end{align*}
Then
\begin{equation}\label{eq:decomp}
 \Delta=X+mP+KH+Zh^2+(Q_0+\theta h)D-(1+m)DE .
\end{equation}
\end{lemma}

\begin{proof}
Expanding the square gives
\[
 X=t-ay+(a^2/4-2\lambda)z+a\lambda w+\lambda^2v .
\]
Since $1-3e+2v-a^2/4+2\lambda=3/4-q-h$,
equation~\eqref{eq:momentF} implies
\begin{align*}
 \Delta-X={}&b^2c(1-p)-f(v)-\lambda^2v\\
 &-a(1-2e+3v+\lambda)w+w^2+(\tfrac34-q-h)z .
\end{align*}
We now use $H,D,h$ in place of $z,w,v$. By
\eqref{eq:mixedmom} and \eqref{eq:h} the substitutions are
\[
 z=H-e^2+3ev-v^2+aw,\qquad
 w=b(q^2+h)-D,\qquad v=bq-h/2 .
\]
In particular, writing $r=q^2+h$ and using $D^2=rD-DE$ gives
$w^2=b^2r^2+arD-DE$. Collecting the coefficients of $H,D,DE$
first and then the powers of $h$ gives
\begin{align}
 \Delta-X={}&(\tfrac34-q-h)H-DE
  +a\left(\frac{1+2q}{4}+\frac h2\right)D \notag\\
 &-\frac{ba}{4}h+Jh^2+\frac{h^3}{8}, \label{eq:firstexp}\\
 P={}&vH+DE-a\left(b(1-p)+\frac h2\right)D \notag\\
 &-b^2qh-\frac{b(3p-1)}4h^2+\frac{h^3}8 . \label{eq:secondexp}
\end{align}
In particular the coefficients of $h$ alone in \eqref{eq:firstexp}
and \eqref{eq:secondexp} are $-ba/4$ and $-b^2q$. Subtracting $m$
times \eqref{eq:secondexp} from \eqref{eq:firstexp} cancels these
terms, giving \eqref{eq:decomp}.
\end{proof}

\section{Estimating the deficit}\label{sec:scalar}

We first bound the coefficients of $H$ and $h^2$ in
Lemma~\ref{lem:decomp}. All terminating decimals below are exact
rationals.

\begin{lemma}\label{lem:coeff}
For $1/\sqrt3\le p\le 1/\sqrt2$ we have
\[
 0\le m\le 1.03,\qquad K\ge c/2,\qquad Z>1/4 .
\]
If also $p\ge 2/3$, then $Z>3/10$.
\end{lemma}

\begin{proof}
On this interval $q=p(1-p)$ decreases and $bq=p^3(1-p)$ increases.
Thus
\[
 \frac15<q\le\frac14,\qquad
 -\frac1{16}\le h\le\frac14,\qquad
 bq\ge\frac{\sqrt3-1}{9}>0.081 .
\]
Since $a\le 1/3$, this gives $0\le m\le 1.03$.
Substituting $h=2(bq-v)$ into $K$ yields
\[
 K=\frac c2+\frac{(2p-1)^2(2b+1)}4+(2-m)v\ge\frac c2 .
\]
The derivative of $16J$ with respect to $p$ is
$4p^2(4p-3)+8p+4>0$ on this interval, and
\[
 J(1/\sqrt3)=\frac{25+8\sqrt3}{144},\qquad
 J(2/3)=\frac{409}{1296}.
\]
The term $mb(3p-1)/4$ in $Z$ is nonnegative. Further,
$(1-m)h/8\ge-1/128$, by $h\ge-1/16$ when $m\le1$ and by
$m-1\le0.03$, $h\le1/4$ when $m>1$. Subtracting $1/128$ from
the two displayed values of $J$ gives the asserted bounds.
\end{proof}

Since $K\ge0$, Lemma~\ref{lem:mixed} gives $KH\ge (K/c)DE$.
Dropping $X+mP\ge0$ in \eqref{eq:decomp} now yields
\begin{equation}\label{eq:reduce}
 \Delta\ge Zh^2+(Q_0+\theta h)D-NDE,\qquad
 N=1+m-K/c .
\end{equation}
Recall that $D,E\ge0$ and $D+E=q^2+h$. For $p\le 2/3$ we can
replace $N$ by a constant depending only on $p$ and complete a square.
Closer to $1/\sqrt2$ we retain the dependence of $N$ on $h$ to
obtain a positive multiple of $DE$ even when $a=0$.

\subsection{The range \texorpdfstring{$1/\sqrt3\le p\le 2/3$}{from 1/sqrt(3) to 2/3}}

By Lemma~\ref{lem:coeff}, $N\le M=1/2+m$. Using $m=a/(4bq)$ gives
\begin{equation}\label{eq:margin}
 Q_0-Mq^2=\frac{(1-p)(1+p-3p^2-p^3)}{2}\ge\frac1{162}.
\end{equation}
Indeed, $1+p-3p^2-p^3$ is decreasing on this interval and has
value $1/27$ at $2/3$.

We also have $0\le M-\theta\le\sqrt M$. The lower bound follows from
$\theta\le(1+m)/6$. For the upper bound use
$\theta=2bqm(1+m)\ge0.16m(1+m)$ to obtain
\[
 M-\theta\le 0.5+0.84m-0.16m^2
 \le 0.7+0.5m\le\sqrt{0.5+m}.
\]
The middle inequality holds because the quadratic
$0.20-0.34m+0.16m^2$ has negative discriminant and positive leading
coefficient. The last follows from
\[
 0.5+m-(0.7+0.5m)^2=0.01+m(0.3-0.25m)>0
\]
for $0\le m\le1.03$.
Replacing $N$ by $M$ in \eqref{eq:reduce} and using $E=q^2+h-D$,
we conclude from \eqref{eq:margin} that
\begin{equation}\label{eq:middle}
 \begin{aligned}
 \Delta&\ge (Q_0-Mq^2)D+Zh^2-(M-\theta)hD+MD^2\\
 &\ge \frac{D}{162}+\left(\frac{|h|}{2}-\sqrt M\,D\right)^2 .
 \end{aligned}
\end{equation}

\subsection{The range \texorpdfstring{$2/3\le p\le 1/\sqrt2$}{from 2/3 to 1/sqrt(2)}}

Here $0\le a\le1/9$, $q\le2/9$, and $bq\ge8/81$, so
$m\le81a/32$. Inserting $v=bq-h/2$ into $K$ gives
\[
 N=N_0+\frac{1-m/2}{c}h,\qquad
 N_0=m+\frac{2q-1/2+3a/2}{1+a}.
\]
Since $2q-1/2\le-1/18$ and $1+a\le10/9$,
\[
 N_0\le\frac{81}{32}a+\frac32a-\frac1{20}
 \le4a-\frac1{25},
\]
where the last step uses $a/32\le1/288$. The coefficient of $h$ in
$N$ lies in $[0,2]$. Thus, with $x_+=\max\{x,0\}$,
\begin{equation}\label{eq:N}
 N\le 4a-\frac1{100}+2(h-0.015)_+ .
\end{equation}
Indeed $N-N_0\le 2h_+\le0.03+2(h-0.015)_+$.

We next show that
\begin{equation}\label{eq:absorb}
 2(h-0.015)_+DE\le0.18h^2 .
\end{equation}
It suffices to consider $0.015<h\le1/4$. Since
$4DE\le(q^2+h)^2$ and $q^2\le4/81<0.05$, we have
\[
 \frac{2(h-0.015)DE}{h^2}
 \le \frac{(h+0.05)^2}{2h}
 =\frac12\left(h+0.1+\frac{0.0025}{h}\right).
\]
The last function is convex. Its values at $0.015$ and $1/4$ are
$169/1200$ and $0.18$, respectively, proving \eqref{eq:absorb}.

Now $q>1/5$ gives $Q_0\ge0.35a$, whence
$Q_0-4aq^2\ge0.15a$. Also $0\le\theta\le4a$. Combining
\eqref{eq:reduce}, \eqref{eq:N} and \eqref{eq:absorb}, and expanding
$-4aDE$ using $E=q^2+h-D$, we obtain
\begin{align*}
 \Delta&\ge (Z-0.18)h^2+\frac{DE}{100}
 +(Q_0-4aq^2)D-(4a-\theta)hD+4aD^2\\
 &\ge (Z-0.18-a)h^2+\frac{DE}{100}+0.15aD .
\end{align*}
In the last line we used $4aD^2-4a|h|D\ge-ah^2$. By
Lemma~\ref{lem:coeff},
$Z-0.18-a>0.30-0.18-1/9=2/225>1/120$. We have proved
\begin{equation}\label{eq:large}
 \Delta\ge \frac{h^2}{120}+\frac{DE}{100}+\frac{3a}{20}D .
\end{equation}

\begin{proof}[Proof of Proposition~\ref{prop:target}]
For $b\le4/9$ the claim follows from Lemma~\ref{lem:small} and
\eqref{eq:middle}. For $4/9<b<1/2$ use \eqref{eq:large} with
$a=1-2b$.

Suppose $b=1/2$ and put $s=\min\{D,E\}$. If $r=D+E\ge q^2/2$,
then $\max\{D,E\}\ge q^2/4$, so $DE\ge sq^2/4$. Otherwise
$h^2=(r-q^2)^2>q^4/4$ and $s\le r/2<q^2/4$, giving $h^2>q^2s$.
In either case \eqref{eq:large} implies $\Delta\ge q^2s/400$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:graphon}]
Proposition~\ref{prop:target} proves \eqref{eq:bound}. For $0<b<1/2$,
or for $b=1/2$ with $D\le E$, apply Lemma~\ref{lem:clique} to $W$.
When $b=1/2$ and $E<D$, apply the lemma to $1-W$, whose density is
still $b$ and whose first degree weight is $E$. This proves
\eqref{eq:stability} in both cases. In particular $\Delta=0$ forces
membership in $\Ext_b$. The evaluation following the theorem and
color reversal show that every member attains equality.
\end{proof}

\section{Labeled paths and edit distance}\label{sec:finite}

We give the passage to finite graphs explicitly, keeping track of
the error in the red density. Represent an $n$-vertex coloring $G$
by its red adjacency graphon $W_G$ on $n$ equal intervals, with
zero on the diagonal blocks. Then $\int W_G=(1-1/n)\rho(G)$.
Choosing seven vertex labels independently and uniformly gives
\begin{equation}\label{eq:collision}
 0\le F(W_G)-\frac{N_{\Path}(G)}{n^7}\le\frac{21}{n}.
\end{equation}
Indeed, on distinct labels the integrand is exactly the indicator
of a copy. The probability of a repeated label is at most
$\binom72/n$. Also, for any two graphons $W,W'$,
\begin{equation}\label{eq:Lip}
 |F(W)-F(W')|\le6\norm{W-W'}_1 .
\end{equation}
To see this, replace the factors in the path integral one at a time
and bound the other five factors by one.

\begin{proof}[Proof of Theorem~\ref{thm:finite}]
Fix a target density $\beta$. Interpolate linearly from $W_G$ towards
the constant one if $\int W_G<\beta$, or towards zero if
$\int W_G>\beta$, stopping at a graphon $W'$ of density $\beta$.
If $\int W_G=\beta$, take $W'=W_G$. The change has constant sign, so
\begin{equation}\label{eq:adjust}
 \norm{W'-W_G}_1=\left|\beta-\int W_G\right|
 \le |\rho(G)-\beta|+1/n .
\end{equation}
Equations~\eqref{eq:collision}--\eqref{eq:adjust} show that every
limit in the definition of $I(\Path,\beta)$ is at most
$\sup_{\int W=\beta}F(W)$. Theorem~\ref{thm:graphon} evaluates this
supremum.

For $\beta\le1/2$, put the vertices of the red clique in the
construction of Theorem~\ref{thm:finite} first. Then $W_G$ converges
in $L^1$ to $W_{[0,\sqrt{\beta}]}$, since rounding the clique size
and deleting the diagonal blocks change the graphon on a set of
measure at most $3/n$. By \eqref{eq:collision} and \eqref{eq:Lip}
the normalized counts converge to the graphon maximum.
For $\beta>1/2$ reverse the colors and the order of the path.
This proves both the claimed formula and
$I(\Path,\beta)=\max_{\int W=\beta}F(W)$.
\end{proof}

The proof of stability also gives a bound on the number of pairs that
must be recolored. We state it for $\beta\le1/2$, with color reversal
understood for the upper half of the interval.

\begin{corollary}\label{cor:finite}
Fix $0<\beta\le1/2$ and let $G$ be a coloring on $n\ge2$ vertices.
Suppose
\[
 |\rho(G)-\beta|\le\delta,\qquad
 N_{\Path}(G)/n^7\ge I(\Path,\beta)-\varepsilon
\]
for $\delta,\varepsilon\ge0$. By recoloring at most
$O_\beta((\varepsilon+\delta+1/n)n^2)$ pairs one can obtain the
clique construction of Theorem~\ref{thm:finite}, allowing its color
reversal when $\beta=1/2$.
\end{corollary}

\begin{proof}
The graphon $W'$ in \eqref{eq:adjust} has deficit at most
$\varepsilon+6(\delta+1/n)$ by \eqref{eq:collision} and \eqref{eq:Lip}.
Use $Y=W'$, except that when $\beta=1/2$ we may take $Y=1-W'$ to
ensure that the smaller of the two weights is $D(Y)$. By
Proposition~\ref{prop:target} and \eqref{eq:threshold},
\[
 \norm{Y-W_{C_0}}_1\le
 \frac{4(\beta^{-1}+\beta^{-2})}{\eta_\beta}
 \bigl(\varepsilon+6(\delta+1/n)\bigr),
\]
where $C_0$ is the degree threshold set for $Y$. It is a union of
vertex intervals. Enlarge or shrink it to a union $C$ of exactly
$\lfloor n\sqrt{\beta}\rfloor$ such intervals. Nesting gives
\[
 \norm{W_C-W_{C_0}}_1
 \le \bigl\lvert |C_0|^2-\beta\bigr\rvert+\bigl\lvert\beta-|C|^2\bigr\rvert
 \le \norm{Y-W_{C_0}}_1+2/n .
\]
By \eqref{eq:adjust}, either $W_G$ or, in the reversed case, $1-W_G$
is within $\delta+1/n$ of $Y$. Each unordered pair that needs to be
recolored contributes $2/n^2$ to the distance from that graphon to
$W_C$ on the off-diagonal blocks. The triangle inequality gives the
result.
\end{proof}

\section{Concluding remarks}

The dependence on $b$ in \eqref{eq:stability} reflects a change in the
extremal family at density $1/2$. In fact, the best possible constant
in the linear estimate has order $(1-2b)^{-1}$ as $b$ tends to $1/2$
from below. The upper bound follows from \eqref{eq:stability}.
For the lower bound take $W=1-W_S$ with $|S|=\sqrt c$. Its density
is $b$, and every row has integral at least $1-\sqrt c$. For every
$C$ of measure $p$, integration over $C^c\times[0,1]$ therefore gives
\[
 \norm{W-W_C}_1\ge (1-p)(1-\sqrt c).
\]
This stays bounded away from zero as $b$ tends to $1/2$. On the other
hand, evaluating the blue clique gives
\[
 \Delta=b^2c^2\left(\frac1{1+p}-\frac1{1+\sqrt c}\right)
 =\frac{b^2c^2(1-2b)}{(1+p)(1+\sqrt c)(p+\sqrt c)} .
\]
This proves the claimed order and explains why both colors enter the
stability estimate at $b=1/2$.

For $P_{E^\ell N^\ell}$ the path integral is
$\ip{A^\ell\one}{B^\ell\one}$. The relation $\Pi B\Pi=-\Pi A\Pi$
holds for every arm length, but for $\ell\ge4$ the expansion involves
further iterates of $L$ on $g$. It would be interesting to find an
analogue of Lemma~\ref{lem:decomp} for these longer paths and to
determine whether the same linear stability conclusion holds for the
constructions in \cite[Conjecture~1]{BLMPV}.

\bibliographystyle{plain}
\bibliography{refs}
\end{document}